\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Invasion cycles on branching food webs through eight species}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[2]
\begin{document}
\title[Invasion cycles through eight species]{Invasion cycles on branching food webs through eight species}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Which directed feeding trees allow a sequence of invasions to
return a community to its original membership? We classify every
orientation on at most eight species in the self-limited
Lotka--Volterra model. At order eight, 556 of 1,376 orientations
up to relabelling admit a strict cycle for some coefficients.
Fourteen branching examples contain no smaller cyclic subtree
and no cyclic path. Three of the fourteen survive when every
consumer must have food. Under this condition the overall count
drops to 256. For each negative case we exclude even cycles under
a weak test on departures alone. We give the complete orientation
tables, rational examples and a computer-assisted proof combining
order constraints, signed paths and polynomial dependencies.
\end{abstract}
\maketitle

\section{The first branching exceptions}

Two consumers share a basal resource. Each also has a private food
source and a private predator. Attach one more consumer to just
the shared resource. This can enable a cycle that no path explains.

Let $G$ be a finite oriented tree, with a link $ij$ pointing from
consumer $i$ to prey $j$. Take
\[
 \dot x_i=x_i r_i(x),\qquad r_i(x)=b_i-d_i x_i+\sum_{j\sim i}A_{ij}x_j,
 \qquad d_i>0,
\]
where $A_{ij}>0>A_{ji}$ on each feeding link $ij$. A community is
a nonnegative equilibrium. Its support consists of its positive
species. A strict arrow between distinct communities requires
a positive source rate for each species entering the support
and a negative target rate for each species leaving it. The
departure rule requires only nonpositive target rates for leavers.
Missing species outside the two supports undergo no test.
Invasion graphs arise in analyses of persistence and assembly
\cite{HS,SS,B}. As in Senge \cite{S}, the question concerns
cycles of equilibrium replacements, without any assertion that a
fixed trajectory is periodic.

All coefficients may be chosen but must stay fixed around a cycle.
In the free model $b_i$ is unrestricted. In the obligate model
$b_i\le0$ whenever $i$ has a prey anywhere in $G$. In particular,
food outside a proposed support is unavailable. We call a tree
positive for a model if it admits a strict cycle for some choice
of the permitted coefficients. Isomorphisms preserve directions.

\begin{theorem}[Computer-assisted, using \protect\cite{F,P} and the ancillary files]\label{classification}
Every orientation on at most five vertices is negative in both
models. The appendix classifies both models at orders six to eight. In each model every negative case excludes
all departure cycles. All positive cases have rational realizations.
In the obligate case they can have strictly negative growth at all
consumers and strictly positive growth at all basal species.
\end{theorem}

\begin{center}
\begin{tabular}{crrrrr}
\toprule
&\multicolumn{3}{c}{Up to relabelling}&\multicolumn{2}{c}{Labelled positives}\\
$n$&All&Free&Obligate&Free&Obligate\\\midrule
6&91&7&2&5,040&1,440\\
7&350&77&29&337,680&123,480\\
8&1,376&556&256&17,498,880&8,161,440\\
\bottomrule
\end{tabular}
\end{center}

Here is another way to read the free classification. A turn on
a path occurs when its two edges point both in or both out.
At order six the complete list consists of the following.
\begin{itemize}[leftmargin=1.5em]
\item A path has turns at both vertices next to the ends.
\item Two adjacent centres each have two private leaves, one prey
and one predator.
\item A centre has arms of lengths $2,2,1$. The long arms start
in the same direction relative to the centre, the short one in
the opposite direction. Exactly one of the long arms turns at
its middle vertex.
\end{itemize}
Through order seven a tree is positive exactly when it contains one
of these oriented trees. At order eight this covers 539 cases.
Three further paths have turns next to the ends and escape the
six-node test. The last fourteen are the branching trees in the
second appendix table. In particular all their proper subtrees are
negative. Examples 171, 225 and 354 alone among these fourteen are
positive under the obligate restriction.

\subsection*{A cycle with every consumer obligate}
Number vertices from zero. Write $K_{ij}=1$ for $ij$ a feeding
link and $K_{ij}=-1$ on the reverse pair. Use zero elsewhere.
For the opening example take the links
\[
 10,\ 20,\ 30,\ 14,\ 51,\ 26,\ 72.
\]
Use $A=K$, $d_i=1/10$ and
$100b=(100,-22,-27,-18,65,-18,38,-21)$. The sequence of supports,
written as lists of vertex labels, is
\[
 0135\to01356\to01236\to01246\to01267\to01257\to0135.
\]
The minimum positive abundance, minimum entry rate and minimum
absolute departure rate are respectively
\[
 \frac{1081}{51505},\qquad \frac{453109}{3040100},\qquad
 \frac{11127}{1030100}.
\]
For example the first arrow adds species 6, which has no resident
neighbour there. The next adds 2 and displaces 5 through changes
transmitted by 0 and 1. All eight species occur. Removing species
3 leaves a tree with only two vertices in one colour class, an
exclusion in the unrestricted model \cite{F}. These conclusions
concern existence across parameters, not the effect of a field
removal at measured coefficients.

\section{Reducing the exclusion problem}

By multiplying rows of the rate equations and changing abundance
units by positive factors, we may take $A=K$. Start at any root
with an arbitrary row and column factor. Each neighbour's column
factor is fixed by the root row, and its row factor by the root
column. Continue outwards. All $d_i$ remain positive and all rate
signs are preserved. Put $M=D-K$, where $D=\operatorname{diag}(d_i)$.
Every principal determinant is positive since the quadratic form
is positive and the corresponding block can be joined to the
identity by a straight line of invertible matrices.

For any permitted set $U$ there is a unique saturated community
supported in $U$ with nonpositive rates for missing members of $U$.
Indeed, within $U$ the map $z\mapsto[z+\delta(b-Mz)]_+$ is a
contraction for sufficiently small $\delta>0$. The squared norm
of $(I-\delta M)v$ for unit $v$ is $1-2\delta v^\top Dv+
\delta^2\|Mv\|^2<1$ uniformly and clipping does not expand distances.
The fixed point gives the claim. Denote its support by $F(U)$.
Every feasible support identifies a unique community. A departure
arrow $R\to T$ says exactly $R\ne T$ and $F(R\cup T)=T$.
In particular no arrow can strictly shrink support.

\begin{lemma}\label{serial}
A cycle of departure arrows implies a cycle of arrows with a
single entrant of positive source rate and the weak departure test.
On such a step from $S$ with entrant $h$, in the component of $h$
on $S\cup\{h\}$ every abundance changes. Its sign of change is
the product of the successive influences from $h$, starting with
a positive change at $h$. Other components are unchanged.
\end{lemma}
\begin{proof}
Suppose the single-entrant graph is acyclic. Given a departure
arrow $R\to T$, start at $R$ and stay in $R\cup T$. At any reached
support $Q\ne T$ some $h\in T\setminus Q$ has positive rate,
or else both $Q$ and $T$ would be saturated on $Q\cup T$.
The support $F(Q\cup\{h\})$ must contain $h$, since otherwise it
would coincide with $Q$ by uniqueness on $Q$. It supplies a
single-entrant step. Finiteness and acyclicity force arrival at
$T$. Replacing each arrow in a departure cycle would contradict
acyclicity.

Write $\Delta=y-x$ on one such step. Each changed old resident $i$
has a neighbour $j$ with $K_{ij}\Delta_j$ of the same strict sign
as $\Delta_i$, by subtracting balances, or using
$\sum_j K_{ij}\Delta_j\le d_i\Delta_i<0$ at a loss. Tracing these
neighbours cannot reverse immediately. In a tree it must reach $h$.
The changed set is connected. An unchanged resident cannot touch
it, since exactly one input would then change.
\end{proof}

\subsection*{Smaller trees}
For the free model suppose every proper subtree has already been
excluded. In a nonconstant closed walk every species occurs.
Otherwise delete the unused vertices and project onto a varying
component, discarding repeated states. Each leaf must be absent
somewhere too. Substitution of a permanently present leaf $j$ into
its parent's rate adds $1/d_j$ to the parent's damping and changes
its intercept. The projection is nonconstant because the leaf is
determined by its parent. A consumer leaf must consequently have
$b_j\le0$ by its departure and a resource leaf must have $b_j>0$
by its occurrence.

Both ends of each edge must occur together somewhere. Otherwise
cut it and project onto the component on the consumer side. Its
balance is unchanged when present. At its departure the removed
food input can only reduce its target rate. All other remaining
rates are unchanged. This projection varies since the consumer
occurs but is absent whenever its food occurs. A smaller departure
cycle would follow. We impose none of these reductions in the
obligate calculation.

\section{Encoding and certificates}

For every set $U$ let $v^U$ equal $M_{UU}^{-1}b_U$ on $U$, extended
by zeros. These are unrestricted linear solutions. A coordinate
depends only on its own component, with zero for nonmembership.
A missing species $i$ at a feasible $U$ has rate of the same sign
as $v_i^{U+i}$, since the two differ by a positive Schur complement,
a ratio of principal determinants.

\subsection*{Necessary sign constraints}
For each $i$ take strict comparisons of its component coordinates
and zero. Include irreflexivity, asymmetry and
$a>c\Rightarrow(a>b\text{ or }b>c)$ for a third value $b$.
Ties are allowed. For $U,V$ both containing $i$ use
\[
 d_i(v_i^U-v_i^V)=\sum_j K_{ij}(v_j^U-v_j^V).
\]
A positive left side requires a positive term. Each positive term
requires a positive left side or some negative term. Include both
orders.

No arrow enters the empty support since it would shrink support.
Select a nonempty family of feasible nonempty supports, requiring all
their own coordinates to be positive. Through seven vertices the
free computation can require exactly one incoming and one outgoing
departure arrow per selected support, including all arrows on them.
A shortest cycle has no extra arrow. For the eight-vertex search
and the obligate test we use Lemma~\ref{serial}. Choose arrows between
selected supports, each adding one species, with every selected
support having at least one incoming and one outgoing arrow.
Impose the required entry, departure and change signs on chosen arrows.
In the obligate model forbid $v_i^{\{i\}}>0$ at every consumer,
and disallow supports with a positive consumer lacking any prey.
Other restrictions based on smaller trees are used only as justified
above.

These implications are encoded as clauses. A real cycle supplies a
satisfying assignment. Satisfiability by itself gives no example.
We test positive proposals separately by exact arithmetic.

\subsection*{Comparing pairs of rows}
Put $L_i(U)=d_i v_i^U-\sum_j K_{ij}v_j^U$.
This equals $b_i$ on membership and otherwise lies on the side
given by the augmentation sign. Thus, for example,
$L_i(U),L_i(V)\le b_i$ and $L_i(W),L_i(Z)\ge b_i$ imply
$L_i(U)+L_i(V)\le L_i(W)+L_i(Z)$. If for each summand separately
the left pair can be matched to the right pair with both contributions
at least as large, every comparison must be an equality. Any strict
comparison, including among the four bounds, gives a forbidden
conjunction. We allow different matchings for different summands.

\subsection*{Positive polynomial dependencies}
Two instances require stronger exclusions in our calculation.
For a connected $U$ let $q_{i,U}$ be row $i$ of the adjugate of
$M_{UU}$ padded by zeros. Write $Z(V)$ for the sum over matchings
of $V$ of the product of $d_j$ over uncovered vertices. Then
\[
 Z(V)=\det M_{VV},\qquad
 (q_{i,U})_j=\left(\prod_{ab\ {\rm along}\ P_{ij}} K_{ab}\right)
 Z(U\setminus P_{ij})\quad (j\in U).
\]
Indeed in the determinant the only nontrivial permutation cycles
are transpositions of weight one including the permutation sign.
In the cofactor the unique path from $i$ to $j$ is forced. Closing
it by a formal entry at $(j,i)$ shows that its permutation sign
cancels the minus signs from the path entries. The rest gives the
displayed matching polynomial. Disconnected supports reduce to the
component of $i$.

A strict positive comparison with zero requires $q_{i,U} b>0$,
and its negation requires $-q_{i,U}b\ge0$. For $k$ such signed
rows $Q$ with at least one strict test, a positive row dependence
rules out their conjunction. Our certificates work simultaneously
for every positive $D$. Right multiply $Q$ by the matrix with
columns of $M$ on a specified set $T$ and identity columns elsewhere.
It is invertible with determinant $Z(T)$. Choose $k-1$ columns of the
result. Their maximal minors with alternating row-deletion signs
are nonzero polynomials. All nonzero coefficients across the entire
list of alternating minors must have one common sign. Thus the vector of alternating minors or its negative
is strictly positive on the whole orthant. For every other column,
adjoining it to the chosen columns gives an identically zero
determinant. Laplace expansion therefore gives a positive dependence
on all columns and hence on $Q$. These checks use integer polynomial
arithmetic only.

The two maps are $10,02,30,41,25,46,74$ and $10,02,30,14,25,46,74$.
Thirteen and twelve forbidden conjunctions respectively suffice.
The certificates were discovered using numerical linear programming
and candidate walks. Their check uses the row identities alone.
The resulting two formulas have 194,931 and 196,998 clauses, with
64,833 and 110,975 checked proof steps respectively.

\section{Accounting for the cases}

We give two elementary exclusions used to shorten the calculation.
Throughout a closed walk, fix a species of constant abundance by
absorbing its input into the neighbouring intercepts. Each component
then carries a closed walk, possibly constant.

\begin{lemma}\label{joined}
Suppose some vertex $z$ has the following property. In each branch
starting there, including its link to $z$, either all children eat their parents or all parents eat
their children. Then there is no departure cycle.
\end{lemma}
\begin{proof}
First consider a branch where children eat parents, including the
link to $z$. For a fixed permitted subset, all saturated abundances in
the branch increase weakly and continuously with the imposed value of
$z$. Indeed, for a permitted child with imposed parent abundance $w$
solve
\[
 d_i u+\sum_{j\text{ child of }i}v_j(u)=b_i+w
\]
for its abundance $u$, taking zero if the left side at zero is already
at least the right side. Each child response $v_j$ is continuous and
nondecreasing by induction. A forbidden species has constant response
zero. This also proves the claim for descendants by composition.

Prove the lemma inductively on the number of vertices, the singleton
being immediate. At each row of a putative closed walk replace the
branch abundances by their saturated values on that row's branch
support with $z$ fixed at its walk minimum. This may shrink supports. For each step the actual
target solves the branch problem on the union of both supports
at the target value of $z$. Lowering this value cannot bring back
any lost coordinate. The new union solution hence agrees with the
new target solution and is saturated on that union. Thus the new rows
give a closed departure walk after repeats are discarded. Induction on the smaller branch with this fixed input
makes the projection constant. It is a lower bound at every row,
attained whenever $z$ is minimal.

On a branch where parents eat children, if $z$ falls its adjacent
prey cannot fall. Such a prey, having less damping and predation,
would require a falling prey of its own by the two rate tests.
Continuing gives a contradiction at a leaf. On a step down to the
minimum of $z$, therefore, no prey of $z$ falls and no predator
of $z$ rises. Its own rate would strictly increase from zero,
an impossibility. Hence $z$ is constant and induction finishes.
\end{proof}

\begin{lemma}\label{pressure}
If every species except $y$ has at most one predator, and all predators
of $y$ are top predators, there is no departure cycle.
\end{lemma}
\begin{proof}
When $y$ does not fall, none of its predators falls, by propagating
a required fall through the predator's other prey to a leaf. When
$y$ falls, no prey of $y$ can fall by the same reasoning. The pressure
$\sum_{i\text{ eats }y}x_i$ must then rise strictly because damping
at $y$ decreases and its target rate is nonpositive. Pressure never
falls. Closure forces constancy of $y$. Each remaining component
has at most one predator per species. Root at its unique top predator
and apply Lemma~\ref{joined}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{classification}]
Grow shapes from one vertex by attaching leaves in every possible
position, then orient each edge in both possible ways independently.
Encode a rooted tree as the sorted list of its child encodings with the
direction to each child. Take the least encoding over roots. This
identifies precisely the isomorphism classes by induction, and every
tree is found since it has a leaf. Counting labellings by dividing
$n!$ by the automorphism group order gives total
$2^{n-1}n^{n-2}$ at each order $n\ge2$ as a cross-check.

We import two results, both for unrestricted growth. A tree
with a bipartition class of size at most two has no departure
cycle \cite{F}. An oriented path with no two turns at distance
three or at least five has no departure cycle \cite{P}.
The first result covers all shapes through five. Of the remaining
shapes at six, the path, the two adjacent centres and the three
arms give $32$ orientations each on fixed vertices. Twenty have
strict examples, respectively $8,8,4$. The basic comparison test
excludes the other $76$. At seven the bipartition exclusion covers
$80$. The $77$ with a positive six-vertex subtree inherit strict
examples by leaving the added vertex absent. Of the rest, $192$
fail the comparison test and one (tree \texttt{T4}, mask 43 in \texttt{checks/balance.py}) fails with pair comparisons added.

At eight use the same inheritance for $539$ orientations. The signed path
expansion below supplies three more positives. Among the remaining
$834$, take in order $120$ bipartition exclusions, $240$ by
Lemma~\ref{joined} and $17$ other paths excluded by \cite{P}.
Of the $457$ left, fourteen have the examples in the appendix
and eight satisfy Lemma~\ref{pressure}. For the remaining $435$
the serial comparison test, refined as above, gave $433$ exclusions
without the polynomial dependencies and the last two with them.
The total here was $87{,}899{,}023$ checked clause additions.

For obligate feeding only the $640$ free positives across the three
orders need further work. We used direct witnesses in $146$ cases,
including extensions of six-path examples with their basal species
still basal in the larger tree. In $141$ more, fitting intercepts
for proposed supports at fixed damping yielded strict examples.
All $287$ were checked by rational elimination twice, once by
eliminating leaves first. Their intrinsic signs are as asserted.
The serial test without smaller-tree assumptions excluded the other
$353$ by $10{,}882{,}935$ checked additions. In particular no
inheritance assumption on a newly obligate species enters the count.
\end{proof}

\subsection*{What must still be checked by a reader}
The source archive includes the verification programs under
\texttt{anc/}. See \texttt{anc/verify.py} for the short check and
the full proof replay. The earlier cases are in \texttt{checks/}
and \texttt{results/} there. For the following files use paths
relative to \texttt{anc/branching/}. The programs regenerate the
clauses and proof traces.
Each derived clause is checked by assuming its negation and following
unit propagation to contradiction, up to a derived empty clause.
The archive records digests so the large traces need not be retained.
We used CaDiCaL 3.0.1 with text LRAT proofs. In the supplement,
\texttt{checks/recertify.py} regenerates the main batches,
\texttt{checks/finish.py} uses the polynomial certificates in
\texttt{results/circuits.jsonl}, and \texttt{checks/diet\_catalog.py}
verifies \texttt{results/obligate\_examples.jsonl}.
Each gives the links, rational $d,b$ and the tour in the mask
convention of Appendix B. The file \texttt{results/catalog.csv}
identifies the free cases from orders two through eight.
Join \texttt{results/diet.jsonl} to the free positives on order
and index for the obligate calculation.

Here is the clause inventory. Every row uses the coordinate
comparisons, support selection bits and arrow bits of Section~3.
In the basic test an additional prefix bit for each arrow records
whether it or an earlier arrow in that list has been chosen. A chosen
arrow or a true previous bit forces the bit, and a true previous bit
forbids choosing the arrow. Use separate lists for each support
and direction. In the serial test enumerate only loss subsets of
the negative path labels. For each chosen arrow require every old
resident in the entrant's component to change strictly in its
labelled direction.
\begin{center}
\small
\begin{tabular}{llll}
\toprule
Model and order & Arrows & Smaller-tree clauses & Refinements\\
\midrule
Free 6 & Basic & None & None\\
Free 7 & Basic & Occurrence, varying leaves & Pairs on T4/43\\
Free 8 & Serial & All of Section~2 & Pairs, minors\\
Obligate 6--8 & Serial & None & Pairs, diet\\
\bottomrule
\end{tabular}
\end{center}
Here pairs are added on demand. Minors are used only for cases
259 and 261. Diet clauses impose the consumer and prey tests.
The catalogue of free witnesses includes the three extra paths,
so the positive half also admits direct substitution without
the expansion argument.

For a positive control, \texttt{checks/semantics.py} with
\texttt{--all} evaluated the serial clauses on exact assignments for
640 free and 287 obligate examples, omitting smaller-tree assumptions
throughout this sweep to allow inherited examples. No clause failed.
The check does not certify the translation into clauses. That
translation, the analytic reductions and the code remain part of the
proof. Table lookup requires no solver.

\begin{corollary}
The free strict and departure rules have the same nineteen minimal
patterns through order eight under containment as a subtree
after signed odd subdivision of the pattern.
\end{corollary}
\begin{proof}
A link can be replaced by an odd path with the same product of
signs $K_{ij}$ read from the same end, preserving a cycle
\cite{K}. The three extra paths contract to positive six-paths
by replacing their middle three edges with their product. The
end turns survive. In cases 375 and 392 contract the path
$0,1,4,6$. This gives the six-vertex case with arms $2,2,1$,
with just one turning long arm.

Any other eight-vertex minimal example obtained from order six must
expand one edge by two vertices, since it contains no positive
proper subtree. This gives either a path, a single branch point with
arms $4,2,1$ or $3,2,2$, or two branch points of degree three,
with distance three or with one private arm of length three.
None of the other twelve trees qualifies, as seen from
their parent strings
\texttt{0001122}, \texttt{0001123}, \texttt{0001244},
\texttt{0001456}, \texttt{0001124}.
Thus the seven smallest and twelve others are minimal.
\end{proof}
The full lists at arbitrary order are unknown. The obligate rule
need not be preserved under general signed odd expansions. For
example write $+$ when the left vertex eats the right. The
six-path \texttt{+--+-} is obligate positive. Replacing its fourth
link by \texttt{-+-} gives \texttt{+---+--}, obligate negative by
the table.

There are useful restricted lifts even with obligate consumers
\cite{K}. Adding a leaf preserves existence if we allow the leaf to
be a permanent resident when needed. So does expanding $i\to j$
to $i\to u\leftarrow v\leftarrow j$. Among the $29$ obligate
positives at seven vertices, $24$ arise by adding a leaf. At
eight vertices this explains $237$ of $256$, and the expansion
explains another five. These counts follow by applying both
operations to the earlier rows and deduplicating as above.

\subsection*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the arguments, software and manuscript. The pressure argument
uses a suggestion from a Claude Fable review of earlier work.
Claude Opus 5.6 and Fable 5.2 reviewed an earlier draft without
running code. No independent human verification is claimed.

\clearpage
\appendix
\section{All feeding directions}
A parent string has one digit for each vertex $j=1,\ldots,n-1$,
giving its parent, starting with root 0. For a choice of directions let
$o$ be the sum of $2^{j-1}$ over children $j$ eaten by their parent.
The bit of weight $2^o$ in the indicated hexadecimal integer is one
exactly for a positive case. Leading zeros are retained. The $40$
rows contain $3{,}840$ positions before accounting for symmetries.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
Parents&Free&Obligate\\\midrule
\texttt{00000} & \texttt{00000000} & \texttt{00000000}\\
\texttt{00001} & \texttt{00000000} & \texttt{00000000}\\
\texttt{00011} & \texttt{003c3c00} & \texttt{00000000}\\
\texttt{00014} & \texttt{00000000} & \texttt{00000000}\\
\texttt{00012} & \texttt{00181800} & \texttt{00000000}\\
\texttt{00123} & \texttt{030c30c0} & \texttt{000810c0}\\
\texttt{000000} & \texttt{0000000000000000} & \texttt{0000000000000000}\\
\texttt{000001} & \texttt{0000000000000000} & \texttt{0000000000000000}\\
\texttt{000011} & \texttt{00003ffc3ffc0000} & \texttt{0000144014400000}\\
\texttt{000015} & \texttt{0000000000000000} & \texttt{0000000000000000}\\
\texttt{000012} & \texttt{0000199819980000} & \texttt{0000100010000000}\\
\texttt{000112} & \texttt{003c3c18183c3c00} & \texttt{0000000008000000}\\
\texttt{000144} & \texttt{0000000000000000} & \texttt{0000000000000000}\\
\texttt{000145} & \texttt{0000bdbdbdbd0000} & \texttt{0000150015bd0000}\\
\texttt{000124} & \texttt{003b18cc3318dc00} & \texttt{002000883100cc00}\\
\texttt{000123} & \texttt{003c5a66665a3c00} & \texttt{0000000000000000}\\
\texttt{001234} & \texttt{035e30da5b0c7ac0} & \texttt{000810c81a081ac0}\\
\texttt{0000000} & \texttt{00000000000000000000000000000000} & \texttt{00000000000000000000000000000000}\\
\texttt{0000001} & \texttt{00000000000000000000000000000000} & \texttt{00000000000000000000000000000000}\\
\texttt{0000011} & \texttt{000000003ffffffc3ffffffc00000000} & \texttt{00000000155454401554544000000000}\\
\texttt{0000016} & \texttt{00000000000000000000000000000000} & \texttt{00000000000000000000000000000000}\\
\texttt{0000012} & \texttt{00000000199999981999999800000000} & \texttt{00000000111010001110100000000000}\\
\texttt{0000111} & \texttt{00003ffc3ffc3ffc3ffc3ffc3ffc0000} & \texttt{00003ee83ee814403ee8144014400000}\\
\texttt{0000115} & \texttt{00003ffe3ffd00000000bffc7ffc0000} & \texttt{00001440144000000000144054400000}\\
\texttt{0000155} & \texttt{00000000000000000000000000000000} & \texttt{00000000000000000000000000000000}\\
\texttt{0000156} & \texttt{00000000bffdbffdbffdbffd00000000} & \texttt{00000000155500001555bffd00000000}\\
\texttt{0000112} & \texttt{00003ffc3ffc199819983ffc3ffc0000} & \texttt{00001440144010001888144014400000}\\
\texttt{0000125} & \texttt{00003bbb1998cccc33331998dddc0000} & \texttt{000032201000888833311000dccc0000}\\
\texttt{0001122} & \texttt{003c3c185affff5a5affff5a183c3c00} & \texttt{00080808080101000801010008000000}\\
\texttt{0001126} & \texttt{003c3c185dffffaa55ffffba183c3c00} & \texttt{0000000048c9c98851fbfbaa08040400}\\
\texttt{0001123} & \texttt{003c3c3c5affff6666ffff5a3c3c3c00} & \texttt{00000000080101002001010028000000}\\
\texttt{0001244} & \texttt{003b18cc3b3bdcdc3b3bdcdc3318dc00} & \texttt{002000883120cc883120cc883100cc00}\\
\texttt{0001455} & \texttt{0000bdbdbdbdbdbdbdbdbdbdbdbd0000} & \texttt{0000150015bd3d2815bd3d2815bd0000}\\
\texttt{0001456} & \texttt{0000bdbdfdbf7dbe7dbefdbfbdbd0000} & \texttt{0000150015bf000000aa55aa15bd0000}\\
\texttt{0000123} & \texttt{00003dbc5bda67e667e65bda3dbc0000} & \texttt{00001400120006000600120014000000}\\
\texttt{0001124} & \texttt{003f3d3b18febdec37bd7f18dcbcfc00} & \texttt{0031002008cc00a831017100cc04ec00}\\
\texttt{0001246} & \texttt{003b18ecbfbdfdbdbdbfbdfd3718dc00} & \texttt{002000883500fd0815bd15bd3100cc00}\\
\texttt{0001245} & \texttt{003b5dee3318ddaa55bb18cc77badc00} & \texttt{002040883100cc8851aa008871aacc00}\\
\texttt{0001234} & \texttt{003f5aef66fb3cfc3f3cdf66f75afc00} & \texttt{0028008900a100bc3d00cd02f102fc00}\\
\texttt{0012345} & \texttt{035eb9ff5b0cffd99bff30daff9d7ac0} & \texttt{000810db1a08fbd019df10c8ff191ac0}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\section{Six-species examples and polynomial certificates}
In the example tables $s$ represents the vertices with bits $2^i$ set.
Take $A=K$ and close every tour. Here are all seven positive
six-vertex types up to isomorphism, with $d_i=1/10$.
\begin{center}
\footnotesize
\begin{tabular}{lll}
\toprule
Links&$10b$&Support masks\\\midrule
\texttt{01 21 32 34 54}&\texttt{-2 2 -1 -2 2 -1}&\texttt{30 27 51 54}\\
\texttt{10 12 23 34 54}&\texttt{2 -2 1 -1 2 -2}&\texttt{27 30 54 51}\\
\texttt{10 12 32 34 54}&\texttt{2 -7 3 -12 3 -11}&\texttt{28 29 27 51 54}\\
\texttt{10 12 32 43 45}&\texttt{3 -12 10 1 -9 2}&\texttt{28 29 27 51 54}\\
\texttt{10 02 30 14 51}&\texttt{2 -1 2 -1 2 -1}&\texttt{7 35 11 19}\\
\texttt{01 02 30 14 52}&\texttt{-10 8 12 -6 12 -10}&\texttt{13 29 53 19 11}\\
\texttt{10 20 03 14 52}&\texttt{12 -10 -6 12 12 -10}&\texttt{13 29 53 19 11}\\
\bottomrule
\end{tabular}
\end{center}
\subsection*{The 25 forbidden conjunctions}
Cases 259 and 261 are the two maps listed in Section 3, in that
order. $T$ is the decimal mask for the column transformation.
Read the column string one digit at a time, indexed from zero.
In a test $s{+}k$ use $v^s_{k-1}>0$, and in $s{-}k$ use
$v^s_{k-1}\le0$. Restrict to the component of $k-1$ before
forming the adjugate row. For instance $15{+}2$ requires the
coordinate at species 1 to be positive for vertices $0,1,2,3$.
Each row of the table gives a separate conjunction to forbid.
\begin{center}
\scriptsize
\begin{tabular}{rrll}
\toprule
Case&$T$&Columns&Tests\\\midrule
259 & 31 & \texttt{5241736} & \texttt{15+2 31-5 47-6 91-2 93-3 183+8 219-4 247-7}\\
259 & 31 & \texttt{5713462} & \texttt{15+3 15+4 31-5 47-6 91-2 93-3 215+3 247-7}\\
259 & 31 & \texttt{5714263} & \texttt{15+3 15+4 31-5 47-6 91-2 93-3 247-7 251-4}\\
259 & 31 & \texttt{752163} & \texttt{31+2 31+4 63-6 91-2 93-3 219-4 247-7}\\
259 & 31 & \texttt{752163} & \texttt{31+2 31+4 63-6 91-2 93-3 247-7 251-4}\\
259 & 31 & \texttt{753126} & \texttt{31+2 31+4 63-6 91-2 93-3 215+3 247-7}\\
259 & 31 & \texttt{75362} & \texttt{31+3 31+4 63-6 95-3 215+3 247-7}\\
259 & 31 & \texttt{75632} & \texttt{31+3 31+4 63-6 95-3 219-4 247-7}\\
259 & 31 & \texttt{75632} & \texttt{31+3 31+4 63-6 95-3 247-7 251-4}\\
259 & 91 & \texttt{5734126} & \texttt{31-5 47-6 89+4 91-2 93-3 215+3 247-7 249+6}\\
259 & 95 & \texttt{573462} & \texttt{15+4 31-5 47-6 79+3 95-3 215+3 247-7}\\
259 & 95 & \texttt{574326} & \texttt{15+3 15+4 31-5 47-6 95-3 219-4 247-7}\\
259 & 95 & \texttt{574326} & \texttt{15+3 15+4 31-5 47-6 95-3 247-7 251-4}\\
261 & 31 & \texttt{652173} & \texttt{31+2 31+4 63-6 155-2 157-3 219-4 247-8}\\
261 & 31 & \texttt{652173} & \texttt{31+2 31+4 63-6 155-2 157-3 247-8 251-4}\\
261 & 31 & \texttt{653127} & \texttt{31+2 31+4 63-6 155-2 157-3 215+3 247-8}\\
261 & 31 & \texttt{65372} & \texttt{31+3 31+4 63-6 159-3 215+3 247-8}\\
261 & 31 & \texttt{65732} & \texttt{31+3 31+4 63-6 159-3 219-4 247-8}\\
261 & 31 & \texttt{65732} & \texttt{31+3 31+4 63-6 159-3 247-8 251-4}\\
261 & 31 & \texttt{7651342} & \texttt{31+3 31+4 63-6 119-5 155-2 157-3 215+3 231-8}\\
261 & 31 & \texttt{7652413} & \texttt{31+2 31+4 63-6 119-5 155-2 157-3 219-4 231-8}\\
261 & 31 & \texttt{7652413} & \texttt{31+2 31+4 63-6 119-5 155-2 157-3 231-8 251-4}\\
261 & 31 & \texttt{765342} & \texttt{31+3 31+4 63-6 119-5 155+5 159-3 215+3}\\
261 & 31 & \texttt{765342} & \texttt{31+3 31+4 63-6 119-5 155+5 159-3 219-4}\\
261 & 31 & \texttt{765342} & \texttt{31+3 31+4 63-6 119-5 155+5 159-3 251-4}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\section{Fourteen branching examples}
For the fourteen new examples the first row gives the case number, consumer--prey
pairs and successive supports. The next two rows give $m$, $md$ and
$mb$ separated by slashes. For each support solve $M_{ss}x_s=b_s$, put zeros elsewhere,
and test positivity on the support and the two strict rate conditions.
Case numbers refer to the $457$ remaining orientations in the proof.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
Case&Links&Support masks\\\midrule
171 & \texttt{10 20 30 14 51 26 72} & \texttt{43 107 79 87 199 167}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ 100 -22 -27 -18 65 -18 38 -21}}\\[2pt]
172 & \texttt{01 02 03 14 51 26 72} & \texttt{13 29 93 87 55 166 174}\\
&\multicolumn{2}{l}{\texttt{1000 / 100 100 100 100 100 100 100 100}}\\&\multicolumn{2}{l}{\texttt{/ -594 958 1000 1000 91 -4 628 -389}}\\[2pt]
225 & \texttt{10 20 30 14 51 26 73} & \texttt{55 59 171 235 79 87}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ 100 -15 -23 -14 31 -14 72 -29}}\\[2pt]
226 & \texttt{01 02 03 14 51 26 73} & \texttt{55 59 123 235 205 221 87}\\
&\multicolumn{2}{l}{\texttt{1000 / 100 100 100 100 100 100 100 100}}\\&\multicolumn{2}{l}{\texttt{/ -240 928 958 1000 85 -3 280 -56}}\\[2pt]
255 & \texttt{10 20 03 41 52 46 74} & \texttt{15 79 93 117 245 211 155}\\
&\multicolumn{2}{l}{\texttt{10000 / 178 562 32 10000 1000 32 178 562}}\\&\multicolumn{2}{l}{\texttt{/ 214 193 -8 10000 -3983 -2 309 -2}}\\[2pt]
262 & \texttt{01 02 30 14 25 46 74} & \texttt{15 79 91 211 215 181 157}\\
&\multicolumn{2}{l}{\texttt{1000 / 3 316 3 316 6 10 178 100}}\\&\multicolumn{2}{l}{\texttt{/ -990 1000 724 -714 864 1000 85 -1}}\\[2pt]
305 & \texttt{10 02 30 41 45 56 76} & \texttt{111 121 249 242 246 215 207}\\
&\multicolumn{2}{l}{\texttt{1000 / 178 316 1778 562 3 32 100 3}}\\&\multicolumn{2}{l}{\texttt{/ 759 273 387 -1 -930 31 1000 -2}}\\[2pt]
307 & \texttt{01 02 30 14 45 56 76} & \texttt{47 63 123 243 215 207}\\
&\multicolumn{2}{l}{\texttt{1000 / 3 3162 316 178 6 6 6 56}}\\&\multicolumn{2}{l}{\texttt{/ -44 911 1000 -841 2 8 1000 -2}}\\[2pt]
310 & \texttt{10 02 30 41 54 65 67} & \texttt{47 175 207 219 243 119}\\
&\multicolumn{2}{l}{\texttt{100000 / 316 100000 31623 31623 1000 3162 5623 5623}}\\&\multicolumn{2}{l}{\texttt{/ 100000 100000 32865 -7227 -17637 3157 -100000 8801}}\\[2pt]
312 & \texttt{01 02 30 14 54 65 67} & \texttt{111 207 219 243 119}\\
&\multicolumn{2}{l}{\texttt{10000 / 1000 56234 1000 56234 562 32 32 100}}\\&\multicolumn{2}{l}{\texttt{/ -1786 10000 10000 -24 6008 21 -5935 84}}\\[2pt]
354 & \texttt{10 20 30 41 15 26 74} & \texttt{55 147 211 73 77 109 102 118}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ 100 -22 -57 -4 -4 87 34 -4}}\\[2pt]
356 & \texttt{10 02 30 14 15 26 74} & \texttt{31 153 185 34 38 39 71 77 93}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ 94 -25 8 -1 94 100 17 -1}}\\[2pt]
375 & \texttt{10 02 30 14 25 64 76} & \texttt{31 91 211 215 39 45 61}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ 99 -100 89 -83 100 18 -1 -1}}\\[2pt]
392 & \texttt{01 20 03 41 52 46 67} & \texttt{31 55 119 210 218 91}\\
&\multicolumn{2}{l}{\texttt{100 / 10 10 10 10 10 10 10 10}}\\&\multicolumn{2}{l}{\texttt{/ -59 100 -2 48 -73 -2 60 33}}\\[2pt]
\bottomrule
\end{tabular}
\end{center}
\end{document}